\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A rational series for the sharp Lieb-Oxford constant},
  pdfauthor={Yutong Zhang and Yaoran Yang},
  pdfsubject={The indirect Coulomb energy in three dimensions},
  pdfkeywords={Lieb-Oxford inequality, Coulomb energy, grand-canonical localization}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\CLO}{C_{\mathrm{LO}}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\av}[1]{\mathcal B_{#1}}
\newcommand{\V}{\mathcal V}
\newcommand{\W}{\mathcal W}
\newcommand{\HH}{\mathcal H}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title[A rational series for the sharp Lieb--Oxford constant]%
  {A rational series for the sharp\\ Lieb--Oxford constant}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{December 15, 2026}

\begin{document}
\begin{abstract}
We express the sharp Lieb--Oxford constant $\CLO$ for the indirect
Coulomb energy in three dimensions as an absolutely convergent series
of nonnegative rationals. On a cubic grid with $R$ sites per side,
a finite maximization over lists of site configurations gives a rational
number $A_R$ with $0\le\CLO-A_R\le64R^{-2/15}$.
Localizing a classical state in balls and stopping when the mean
particle number falls to $M$ or below costs at most $12(2/M)^{1/3}$
in the normalized energy. A second localization bounds the spatial
extent. Removing close pairs and configurations with too many particles
then permits discretization. From the maximizing lists we construct
canonical states and obtain $\CLO-C_N=O(N^{-2/9})$ for the sharp
$N$-particle constants $C_N$.
\end{abstract}
\maketitle

\section{The sharp constant}
Let $P$ be a classical $N$-particle state, that is, a symmetric
probability measure on $(\R^3)^N$, $N\ge1$. Assume that its one-body
density $\rho=\rho_P$ belongs to $L^1(\R^3)\cap L^{4/3}(\R^3)$. We use
the normalization
\[
 \int_{\R^3} f(x)\rho(x)\dd x=\E_P\sum_{j=1}^N f(x_j),
 \qquad \int_{\R^3}\rho=N ,
\]
for every bounded Borel function $f$. Write
\begin{equation}\label{eq:base}
 \begin{aligned}
 I(\rho)&=\int_{\R^3}\rho^{4/3},&
 W(P)&=\E_P\sum_{i<j}\frac1{|x_i-x_j|},\\
 D(\rho)&=\frac12\iint_{\R^3\times\R^3}
       \frac{\rho(x)\rho(y)}{|x-y|}\dd x\dd y .
 \end{aligned}
\end{equation}
Here $D$ is the Hartree energy and $W$ the mean Coulomb repulsion.
We assume $W(P)<\infty$. The finiteness of $D(\rho)$ follows from
\eqref{eq:hartree} below. Set
\[
 E_{\rm ind}(P)=W(P)-D(\rho),\qquad G(P)=-E_{\rm ind}(P).
\]
Write $C_N=\sup_P G(P)/I(\rho_P)$ and $\CLO=\sup_{N\ge1}C_N$.
Thus $\CLO$ is the least constant for which the Lieb--Oxford
inequality
\[
 E_{\rm ind}(P)\ge-\CLO I(\rho_P)
\]
holds for every $N$ and every such $P$.

\begin{theorem}\label{thm:main}
Let $R\ge1$ be an integer and let $A_R$ be given by \eqref{eq:score}.
Then
\begin{equation}\label{eq:main}
 A_R\le C_{K_R}\le\CLO\le A_R+64R^{-2/15},\qquad
 K_R=1+\lfloor 2R^{3/5}\rfloor .
\end{equation}
An explicit symmetric $K_R$-particle state $P^{(R)}$ with one-body
density $\rho_R$ satisfies $G(P^{(R)})\ge(A_R-R^{-1})I(\rho_R)$.
The series for $\CLO$ is
\begin{equation}\label{eq:series}
 \CLO=\frac16+\sum_{j=0}^{\infty}
       \big(A_{2^{15(j+1)}}-A_{2^{15j}}\big).
\end{equation}
The summands are nonnegative. After $J\ge0$ differences the remainder
is at most $64\cdot4^{-J}$.
\end{theorem}

Each partial sum can be evaluated by integer arithmetic. The search
runs over lists of $R^3$ configurations, so direct enumeration is
impractical for large $R$. Whether a periodic crystal realizes the
sharp constant in the thermodynamic limit remains open.

\section{The finite formula}
For an integer $R\ge1$ put $B=R^3$ and $\V_R=\{0,\ldots,R-1\}^3$. Define
\[
 d_{ij}=\lfloor |i-j|\rfloor\quad(i,j\in\V_R),\qquad
 c(a)=\min\{k\in\mathbb Z_{\ge0}: k^3\ge a\}.
\]
A subset $S$ of $\V_R$ is admissible if $|S|\le K_R$ and $d_{ij}\ge3$ for any
distinct $i,j\in S$. Take a list $\mathcal S=(S_1,\ldots,S_B)$ of admissible subsets.
Empty sets and repetitions are allowed. Put $a_i=\#\{\nu:i\in S_\nu\}$.
Assign value zero to the all-empty list. With this convention, set
\begin{equation}\label{eq:score}
 A_R=\max_{\mathcal S}
 \frac{\displaystyle\frac12\sum_{i,j\in\V_R}\frac{a_i a_j}{d_{ij}+3}
       -B\sum_{\nu=1}^{B}\ \sum_{\{i,j\}\subseteq S_\nu}\frac1{d_{ij}-2}}
      {\displaystyle R^2\sum_{i\in\V_R} a_i c(a_i)} .
\end{equation}
The first sum is over ordered pairs, including $i=j$. The pair sum
runs once over each two-element subset of $S_\nu$. All roots reduce
to integer comparisons. For instance, for $k\in\mathbb Z_{\ge0}$,
$k\le\lfloor2R^{3/5}\rfloor$ if and only if $k^5\le32R^3$.

Repeating one singleton gives value $1/6$, so $A_R\ge1/6$ and
$A_1=1/6$. Take a maximizing list. For any integer $s\ge1$, embed its
sites in $\V_{sR}$ and repeat each entry $s^3$ times. The list remains
admissible since $K_{sR}\ge K_R$. Its numerator is multiplied by $s^6$
and its denominator by at most $s^6$, since $c(s^3a)\le s c(a)$.
The numerator of the maximizing list is positive. Hence $A_{sR}\ge A_R$.
In particular the partial sum in \eqref{eq:series} through $J$
differences is $A_{2^{15J}}$.

\smallskip\noindent\emph{The first nontrivial grid.}
For $R=2$ the admissible sets are empty or singletons, and every off-diagonal
$d_{ij}$ equals one. Put $v=\sum a_i\le8$ and $u=\sum_{a_i\ge2}a_i$.
The numerator is $v^2/8+\sum a_i^2/24\le (25v+7u)/24$, since
$\sum a_i^2\le v+7u$. For $v>0$ the denominator is $4(v+u)$, so the
quotient is at most $(25v+7u)/(96(v+u))\le25/96$. Taking all eight
singletons once gives $A_2=25/96$.

\subsection*{Outline of the proof}
For unit cells $i,j$, $(d_{ij}+3)^{-1}$ bounds the Coulomb kernel
from below. For distinct cells occupied in the same configuration,
$(d_{ij}-2)^{-1}$ bounds it from above. To obtain the lower bound
on $\CLO$, we distribute the particles uniformly in the occupied cells
and place any missing particles in a distant box. The upper bound must
hold uniformly in the particle number and the spatial extent of the state.

We localize in balls and subdivide only where the mean particle number
exceeds $M$. At each scale at least half the mass of any region requiring
subdivision lies above a density threshold. Summing over scales gives
an error proportional to $I(\rho)$. After rescaling, we replace the
Coulomb kernel in the Hartree term by $(|x|+b)^{-1}$. The decrease in
pair repulsion under deletion then bounds the loss in the regularized
Hartree energy. Independent samples of the resulting occupation variables
give the integer multiplicities in \eqref{eq:score}.

\subsection*{Related work}
Lieb and Oxford \cite{LO} studied the optimal constant in the indirect
energy inequality. For upper bounds on $\CLO$, see Lewin, Lieb and
Seiringer \cite{LLSbound}, P\'alsson \cite{Pal} and Patel \cite{Patel}.
Rosenzweig \cite{Ros} proves existence of optimizers at fixed $N$ and
strict monotonicity of $C_N$. Yang \cite{Yang} gives a finite-cell
approximation for $N=2$.

The Graf--Schenker inequality \cite{GS} localizes the Coulomb interaction
in tetrahedra. Lewin, Lieb and Seiringer \cite[Lemma~4.3]{UEG} apply
it to the indirect energy. We use balls of varying diameters and prove
the corresponding estimate in Lemma~\ref{lem:ball}.

\section{Localization by balls}\label{sec:local}
Localization allows the particle number to fluctuate. We describe a
classical grand-canonical state by a random configuration $X$ in $\R^3$.
We require $|X|\le N_*$ almost surely for some finite $N_*$ that may
depend on the state. Let
\[
 \mu_X=\sum_{x\in X}\delta_x,\qquad
 \E\mu_X=\rho(x)\dd x,\qquad m=\E|X|=\int\rho .
\]
We require $\rho\in L^1\cap L^{4/3}$ and finite mean pair energy $W(X)$
as in \eqref{eq:base}. Thus coincidences have probability zero.
Write $G(X)=D(\rho)-W(X)$. Restriction to a Borel set $U$ gives
$X\cap U$ with one-body density $\rho\ind_U$. For the vacuum $m=0$,
both $G$ and $I$ vanish.

For a ball $U=U(z,s)$ of center $z$ and \emph{diameter} $s$, define the integral
\begin{equation}\label{eq:ball}
 \av L[F]=\int_0^L\frac{2s}{L^2}\dd s
            \int_{\R^3} F(U(z,s))\,\frac{\dd z}{|U(0,s)|}.
\end{equation}
The measure in \eqref{eq:ball} has infinite total mass. Since
$\av L[\ind_U(x)]=1$ for every $x$, Tonelli's theorem gives
\[
 \av L\left[\int_U \rho\right]=m,\qquad
 \av L[I(\rho\ind_U)]=I(\rho).
\]

\begin{lemma}\label{lem:ball}
For every $L>0$,
\begin{equation}\label{eq:loc}
 G(X)\le\av L[G(X\cap U)]+\frac{3m}{2L}.
\end{equation}
\end{lemma}
\begin{proof}
For $r=|x-y|$, the volume of $U(x,s)\cap U(y,s)$ divided by $|U(0,s)|$
is $H(r/s)$, where
\[
 H(u)=\begin{cases}1-\frac32 u+\frac12 u^3,&0\le u\le1,\\
                     0,&u>1.\end{cases}
\]
Indeed the intersection consists of two spherical caps of height $(s-r)/2$
when $r\le s$. Thus
\begin{equation}\label{eq:overlap}
 \av L[\ind_U(x)\ind_U(y)]=\int_0^L\frac{2s}{L^2}H(r/s)\dd s
       =(1-r/L)_+^3=:h_L(r).
\end{equation}
For a finite signed measure $\nu$ on $\R^3$ we have
\[
 \iint H(|x-y|/s)\dd\nu(x)\dd\nu(y)
 =\frac1{|U(0,s)|}\int_{\R^3}\nu(U(z,s))^2\dd z\ge0 .
\]
With $|\nu|$ in place of $\nu$, this integral is bounded by
$|\nu|(\R^3)^2$, which justifies Fubini's theorem. Averaging in $s$
shows that $h_L$ is also of positive type. We use
\begin{align*}
 (1-u)_+^2&=\tfrac13(1-u)_+^3+\tfrac23 H(u),\qquad u\ge0,\\
 w_L(r)&:=\frac{1-h_L(r)}r=\frac3L\int_0^1(1-vr/L)_+^2\dd v,
 \qquad r>0 .
\end{align*}
For $v>0$ the first identity at $u=vr/L$ expresses the integrand as
a convex combination of $h_{L/v}(r)$ and $H(vr/L)$. At $v=0$ the
integrand is constant. Thus $w_L$ is of positive type, with
$w_L(0)=3/L$ by continuity.

Let $D_{w_L}$ and $W_{w_L}$ denote the two energies in
\eqref{eq:base} with $w_L$ in place of the Coulomb kernel. Applying
\eqref{eq:overlap} separately to the nonnegative terms $D$ and $W$ gives
\[
 G(X)-\av L[G(X\cap U)]=D_{w_L}(\rho)-W_{w_L}(X).
\]
Both averages are finite since $0\le h_L\le1$. The charge fluctuation
$\nu=\mu_X-\rho(x)\dd x$ has mean zero. Expanding its quadratic form,
we find
\[
 \begin{aligned}
 0&\le\tfrac12\E\iint w_L(|x-y|)\dd\nu(x)\dd\nu(y)\\
  &=W_{w_L}(X)+\tfrac12 m w_L(0)-D_{w_L}(\rho).
 \end{aligned}
\]
The expansion is integrable since $w_L\le3/L$ and $|X|\le N_*$.
The diagonal of $\mu_X\otimes\mu_X$ contributes $3m/(2L)$, which
gives \eqref{eq:loc}.
\end{proof}

\section{A cutoff on the mean particle number}\label{sec:mean}
For $M>0$ let
\[
 F(M)=\sup\big\{G(X)/I(\rho):0<m\le M\big\},
\]
where $X$ ranges over the states of Section~\ref{sec:local}. Split
the Coulomb kernel at distance $a>0$. Its short-range part
$v_a(x)=\ind_{\{|x|<a\}}/|x|$ has $L^2$ norm $\sqrt{4\pi a}$.
Young's inequality gives $\|v_a*\rho\|_4\le\sqrt{4\pi a}\|\rho\|_{4/3}$.
By H\"older's inequality and the bound $1/a$ on the long-range part,
\[
 D(\rho)\le\sqrt{\pi a}\,I(\rho)^{3/2}+\frac{m^2}{2a}.
\]
Taking $a=m^{4/3}/I(\rho)$ for positive mass yields
\begin{equation}\label{eq:hartree}
 D(\rho)\le(\sqrt\pi+\tfrac12)m^{2/3} I(\rho)
             \le \tfrac52 m^{2/3} I(\rho).
\end{equation}

\begin{proposition}\label{prop:cutoff}
For every $M>0$ and every state of Section~\ref{sec:local},
\begin{equation}\label{eq:cutoff}
 G(X)\le\big[F(M)+12(2/M)^{1/3}\big] I(\rho).
\end{equation}
In particular $\CLO\le16$.
\end{proposition}
\begin{proof}
Suppose first that $\rho$ is supported in a cube of side $s$. Set
$s_j=2^{-j}s$ and $I_0=I(\rho)$. We prove
\begin{equation}\label{eq:ind}
 G(X)\le F(M)I(\rho)
      +6\sum_{j\ge0}\frac1{s_j}
          \int_{\{\rho>M/(2s_j^3)\}}\rho(x)\dd x .
\end{equation}
Choose $J$ so that $s_J^{3/4}I_0^{3/4}\le M$. We argue backwards
from $j=J$ to $j=0$. At level $j$ the assertion is \eqref{eq:ind}
with the sum restricted to $j\le k<J$ and $s_k$ in the $k$th term,
for every state $Y$ with density $g$ supported in a cube of side
$s_j$ and $I(g)\le I_0$.

If $\int g\le M$, the term $F(M)I(g)$ suffices, including for the
vacuum. This proves the assertion at $j=J$ since
$\int g\le s_J^{3/4}I(g)^{3/4}$ by H\"older's inequality.
Suppose now that $j<J$ and $\int g>M$. At most $M/2$ of the mass
lies where $g\le M/(2s_j^3)$. In Lemma~\ref{lem:ball} take
$L=s_{j+1}=s_j/2$. Its error satisfies
\[
 \frac3{s_j}\int g\le
 \frac6{s_j}\int_{\{g>M/(2s_j^3)\}}g .
\]
Each $Y\cap U$ is supported in a cube of side $s_{j+1}$ and satisfies
$I(g\ind_U)\le I_0$. Apply the assertion at level $j+1$ and average.
The average of $I(g\ind_U)$ is $I(g)$. For every $a>0$,
\[
 (g\ind_U)\ind_{\{g\ind_U>a\}}=g\ind_{\{g>a\}}\ind_U ,
\]
so averaging also recovers each term with $k>j$. This proves the
assertion at level $j$. Taking $j=0$ and extending the nonnegative sum
gives \eqref{eq:ind}.

For $u>0$, the reciprocals $s_j^{-1}$ in the sum below double at
each step and are strictly less than $(2u/M)^{1/3}$. Hence
\[
 \sum_{j:\,u>M/(2s_j^3)}s_j^{-1}\le 2(2u/M)^{1/3}.
\]
Multiplying by $6u$, taking $u=\rho(x)$ and integrating proves
\eqref{eq:cutoff} for a state supported in a cube. For a general state
use \eqref{eq:loc} at diameter $L$ and apply the cube estimate to each
restriction. Averaging gives the right side of \eqref{eq:cutoff}
plus $3m/(2L)$. Let $L\to\infty$. Finally, \eqref{eq:hartree} implies
$F(2)\le(5/2)2^{2/3}<4$. Taking $M=2$ gives $\CLO\le16$.
\end{proof}
The error in \eqref{eq:cutoff} is uniform in both the particle number
and the spatial extent of the state.

\section{Occupation probabilities and canonical states}\label{sec:lists}
Let $S$ be a random admissible subset of $\V_R$ with occupation
probabilities $q_i=\mathbb P(i\in S)$. At mesh size $h>0$ define
\begin{equation}\label{eq:grid}
 \begin{aligned}
 \HH_h(q)&=\frac1{2h}\sum_{i,j}\frac{q_iq_j}{d_{ij}+3},&
 \QQ_h(q)&=\frac1h\sum_i q_i^{4/3},\\
 \W_h(S)&=\frac1h\,\E\sum_{\{i,j\}\subseteq S}\frac1{d_{ij}-2}.
 \end{aligned}
\end{equation}
For a uniformly chosen entry of a list, $q_i=a_i/B$. Since
$a_i^{1/3}=R q_i^{1/3}$, the rounded denominator satisfies
\[
 \QQ_h(q)\le \widehat{\QQ}_h(a):=\frac1{hR}\sum_i q_i c(a_i)
 \le \QQ_h(q)+\frac1{hR}\sum_i q_i .
\]
If some cell is occupied, multiplying the numerator and denominator of
$(\HH_h(q)-\W_h(S))/\widehat{\QQ}_h(a)$ by $hB^2$ yields precisely
the quotient in \eqref{eq:score}.

\subsection*{Completion to a fixed particle number}
Choose a row $S$ of a maximizing list uniformly at random. Conditional
on $S$, place one point uniformly and independently in each occupied
unit cell $Q_i=i+[0,1)^3$. The resulting configuration $Y$ has
density $\rho_Y=\sum_i q_i\ind_{Q_i}$. For $x\in Q_i$, $y\in Q_j$,
the distance $|x-y|$ differs from $|i-j|$ by at most $\sqrt3$.
Consequently $|x-y|\le d_{ij}+3$ for all cells and
$|x-y|\ge d_{ij}-2>0$ for distinct occupied cells. Thus
\[
 D(\rho_Y)\ge\HH_1(q),\quad W(Y)\le\W_1(S),\quad
 I(\rho_Y)=\QQ_1(q)\le\widehat{\QQ}_1(a).
\]
The Hartree integral includes $Q_i\times Q_i$ for each $i$, whereas
$W(Y)$ contains only distinct pairs. Since $A_R>0$,
\[
 G(Y)\ge\HH_1(q)-\W_1(S)=A_R\widehat{\QQ}_1(a)
                 \ge A_R I(\rho_Y).
\]

Fix $N\ge K_R$ and $T>0$. Given $Y$, add $N-|Y|$ independent uniform
points in $Q_T'=[R+T,R+2T)\times[0,T)^2$, and permute the $N$ labels
uniformly. The resulting symmetric state $P_T$ has density
\[
 \rho_{P_T}=\rho_Y+\frac{N-\E|Y|}{T^3}\ind_{Q_T'} .
\]
The supports are disjoint. Thus $D(\rho_{P_T})\ge D(\rho_Y)$ and
\[
 I(\rho_{P_T})=I(\rho_Y)+(N-\E|Y|)^{4/3}/T .
\]
The cross interaction is at most $N^2/T$. For two independent uniform
points in the unit cube the mean inverse distance is at most
$\int_{|z|<1}|z|^{-1}\dd z+1=2\pi+1<8$. By scaling, pairs in $Q_T'$
contribute at most $4N^2/T$. Hence
\[
 G(P_T)\ge A_R I(\rho_Y)-5N^2/T .
\]
Taking $T\to\infty$ gives $A_R\le C_N\le\CLO\le16$.
For related constructions see \cite[Appendix~B]{LO}
and \cite[Section~4]{Ros}.

The maximizing list has at least one $q_i\ge1/B$, so
$I(\rho_Y)\ge R^{-4}$. Using $A_R\le16$ in the preceding estimates gives
\begin{equation}\label{eq:witness}
 A_R-\frac{G(P_T)}{I(\rho_{P_T})}
 \le \frac{5N^2+16N^{4/3}}{T I(\rho_Y)}
 \le \frac1R
 \quad\text{for } T=21N^2R^5 .
\end{equation}
For definiteness order the sites lexicographically and order the subsets
by their binary incidence vectors. Choose the lexicographically first
maximizing list. Taking $N=K_R$ and $T=21K_R^2R^5$ in this construction
gives the state $P^{(R)}$ of Theorem~\ref{thm:main}.

\begin{corollary}\label{cor:rate}
For every integer $N\ge3$,
\[
 0\le\CLO-C_N\le64\left\lfloor\left(\frac{N-1}{2}\right)^{5/3}\right\rfloor^{-2/15}.
\]
\end{corollary}
\begin{proof}
Take $R=\lfloor((N-1)/2)^{5/3}\rfloor$. Then $K_R\le N$, so
$A_R\le C_N$ by the construction above. The upper bound in
\eqref{eq:main}, proved in Section~\ref{sec:univ}, gives the assertion.
Since $R\sim(N/2)^{5/3}$, the right side is $O(N^{-2/9})$.
\end{proof}

\subsection*{Approximation by empirical occupation probabilities}
We now allow an arbitrary law for $S$. Since the translation measure
in \eqref{eq:ball} is infinite, a constant error per ball would not be
integrable. An error proportional to the mean particle number integrates
to the same multiple of the total mass.

\begin{lemma}\label{lem:sampling}
Let $S$ be a random admissible set with $m'=\sum_i q_i\le6R^2$, and write
$L=Rh$. Then
\begin{equation}\label{eq:sampling}
 \HH_h(q)-\W_h(S)\le A_R\QQ_h(q)+(2A_R+1)\frac{m'}L .
\end{equation}
\end{lemma}
\begin{proof}
Let $S_1,\ldots,S_B$ be independent copies of $S$, $B=R^3$. Write
$p_i=a_i/B$ for the empirical occupation probabilities and
$\overline{\W}_h$ for the empirical mean of the pair energy in
\eqref{eq:grid}. Separating equal and distinct sample indices yields
\[
 \E[p_i p_j]=(1-B^{-1})q_iq_j+B^{-1}\mathbb P(i\in S,\ j\in S).
\]
Thus $\E\HH_h(p)\ge(1-B^{-1})\HH_h(q)$ and
$\E\overline{\W}_h=\W_h(S)$. The error term satisfies
\[
 B^{-1}\HH_h(q)\le\frac{(m')^2}{6hR^3}\le\frac{m'}L.
\]
For fixed $i$, write $Z_i=\sum_{\nu=2}^B\ind_{\{i\in S_\nu\}}$.
The variable $Z_i$ is independent of $\ind_{\{i\in S_1\}}$ and has
mean $(B-1)q_i$. Expanding the factor $p_i$ in $p_i p_i^{1/3}$ and
using exchangeability of the samples gives
\[
 \begin{aligned}
 \E[p_i^{4/3}]
 &=\E[\ind_{\{i\in S_1\}}p_i^{1/3}]
 =q_i\,\E\left[\left(\frac{1+Z_i}B\right)^{1/3}\right]\\
 &\le q_i(q_i+B^{-1})^{1/3}
 \le q_i^{4/3}+\frac{q_i}R .
 \end{aligned}
\]
The two inequalities follow from concavity and subadditivity of the
cube root. Summing and using the rounding bound in Section~\ref{sec:lists},
\[
 \E\widehat{\QQ}_h(a)\le\E\QQ_h(p)+m'/L\le\QQ_h(q)+2m'/L .
\]
For each sample list we have
$\HH_h(p)-\overline{\W}_h\le A_R\widehat{\QQ}_h(a)$, with both sides
zero for the all-empty list. Taking expectations gives
\[
 \HH_h(q)-\W_h(S)\le A_R\big(\QQ_h(q)+2m'/L\big)+m'/L ,
\]
which is \eqref{eq:sampling}.
\end{proof}

\section{Close pairs and the particle number cutoff}\label{sec:delete}
For $R\ge 2^{15}$ set
\begin{equation}\label{eq:parameters}
 \begin{gathered}
 t=R^{1/15}/2,\qquad M=2t^6,\qquad L=256t^8,\qquad
 h=L/R=(128t^7)^{-1},\\
 b=t^{-4},\qquad \delta=(4t)^{-1},\qquad
 K_R=1+\lfloor 4tL\rfloor .
 \end{gathered}
\end{equation}
Since $R=(2t)^{15}$, we have $t\ge1$ and $4tL=2R^{3/5}$.
We regularize the Hartree kernel at scale $b$. In the pair energy
the Coulomb singularity gives a lower bound of $1/\delta$ for
each pair at distance less than $\delta$.

\begin{lemma}\label{lem:localgrid}
Suppose the one-body density of $X$ is supported in a ball of diameter
at most $L$, with
$m\le M$ and $I=I(\rho)\le1$. With the parameters in \eqref{eq:parameters},
\begin{equation}\label{eq:localgrid}
 G(X)\le (A_R+3t^{-2})I+(2A_R+1)\frac mL.
\end{equation}
\end{lemma}
\begin{proof}
If $G(X)\le0$, the assertion follows from $A_R>0$. Otherwise
\eqref{eq:hartree} gives
$W(X)\le D(\rho)\le\tfrac52(2t^6)^{2/3}I\le4t^4 I$.

\smallskip\noindent\emph{Regularization of the Hartree term.}
Set $k_b(x)=(|x|+b)^{-1}$ and
$D_b(g)=\tfrac12\int g(k_b*g)$. Radial integration gives
\begin{align*}
 \big\||\cdot|^{-1}-k_b\big\|_2^2
 &=4\pi\int_0^\infty\frac{b^2}{(r+b)^2}\dd r=4\pi b,\\
 \|k_b\|_4^4&=4\pi\int_0^\infty\frac{r^2}{(r+b)^4}\dd r
             =\frac{4\pi}{3b}.
\end{align*}
Using Young's inequality for the difference of the kernels and
H\"older's inequality for the potential, we obtain, since $I\le1$,
\begin{equation}\label{eq:soft}
 \begin{aligned}
 D(\rho)-D_b(\rho)&\le\sqrt{\pi b}\, I^{3/2}\le2t^{-2}I,\\
 \|k_b*\rho\|_\infty&\le(4\pi/(3b))^{1/4}I^{3/4}\le2t .
 \end{aligned}
\end{equation}

\smallskip\noindent\emph{Deletion.}
Almost surely all particles lie in the given ball, since the expected
number outside it is zero. If a configuration has $n>K_R$ particles,
delete them all. Its pair energy is at least $n(n-1)/(2L)\ge2tn$,
since $n-1>4tL$. Otherwise delete every endpoint of every pair at
distance less than $\delta$. If $k$ particles are deleted, at least
$k/2$ such pairs disappear, each contributing at least $4t$.

Write $Y\subseteq X$ for the remaining configuration. Its one-body
measure is dominated by that of $X$ and thus has density
$0\le\sigma\le\rho$. In both cases,
\[
 W(X)-W(Y)\ge 2t\,\E(|X|-|Y|)=2t\int(\rho-\sigma).
\]
Since $D_b(\rho-\sigma)\ge0$ by nonnegativity of the kernel and of
$\rho-\sigma$, \eqref{eq:soft} gives
\[
 \begin{aligned}
 D_b(\rho)-D_b(\sigma)
 &=\int(\rho-\sigma)(k_b*\rho)-D_b(\rho-\sigma)\\
 &\le2t\int(\rho-\sigma)\le W(X)-W(Y).
 \end{aligned}
\]
It follows that $G(X)\le D_b(\sigma)-W(Y)+2t^{-2} I$.

\smallskip\noindent\emph{Projection onto cells.}
Enclose the ball in a cube of side $L$ and subdivide it into $R^3$
cells $Q_i$ of side $h$. The cell boundaries have zero intensity.
For arbitrary points in $Q_i,Q_j$ at distance $r$,
$\bigl|r-h|i-j|\bigr|\le\sqrt3 h$. Since $d_{ij}\le |i-j|<d_{ij}+1$,
$3+\sqrt3<5$ and $5h\le b$, we have
\[
 h(d_{ij}+3)\le r+5h\le r+b,\qquad h(d_{ij}-2)\ge r-5h .
\]
For two distinct surviving particles $r\ge\delta=32t^6h$. Thus they
lie in different cells and $d_{ij}\ge3$. As $|Y|\le K_R$, the occupied
cells form an admissible set $S$. Each cell holds at most one particle,
so $q_i=\mathbb P(i\in S)=\int_{Q_i}\sigma$.

Integrating the first distance bound over all cell pairs, including
$i=j$, gives $D_b(\sigma)\le\HH_h(q)$. For surviving pairs,
\[
 \frac{r}{h(d_{ij}-2)}-1\le\frac{5h}{r-5h}
 \le\frac{5}{32t^6-5}\le\frac5{27}t^{-6}.
\]
Consequently, since $W(Y)\le W(X)\le4t^4I$,
\[
 \W_h(S)-W(Y)\le\tfrac5{27}t^{-6}W(Y)
             \le\tfrac{20}{27}t^{-2}I\le t^{-2}I .
\]
Jensen's inequality gives $q_i^{4/3}/h\le\int_{Q_i}\sigma^{4/3}$
and hence $\QQ_h(q)\le I(\sigma)\le I$. Since
$m'=\sum_i q_i\le m\le2t^6\le6R^2$, Lemma~\ref{lem:sampling} yields
\[
 \begin{aligned}
 G(X)&\le\HH_h(q)-\W_h(S)+3t^{-2}I\\
     &\le(A_R+3t^{-2})I+(2A_R+1)m/L .
 \end{aligned}\qedhere
\]
\end{proof}

\section{The universal estimate}\label{sec:univ}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~\ref{sec:lists} gives the lower bound and the canonical
construction. If $1\le R<2^{15}$, then $64R^{-2/15}>16\ge\CLO$.
For $R\ge2^{15}$ take the parameters in \eqref{eq:parameters} and a
state in the definition of $F(M)$. Under $x\mapsto\lambda x$ its
density becomes $\rho_\lambda(x)=\lambda^{-3}\rho(x/\lambda)$.
The mean particle number is unchanged and $D,W,I$ are all divided by
$\lambda$. Taking $\lambda=I(\rho)>0$ therefore reduces the estimate
of $G(X)/I(\rho)$ to the case $I(\rho)=1$.

Apply Lemma~\ref{lem:ball} with diameter $L$. For each ball in the
average, $\int_U\rho\le M$ and $I(\rho\ind_U)\le1$.
Lemma~\ref{lem:localgrid} applies to $X\cap U$. Averaging the two
local quantities $I(\rho\ind_U)$ and $\int_U\rho$ gives $1$ and $m$,
respectively. Thus
\[
 \begin{aligned}
 G(X)&\le \av L[G(X\cap U)]+\frac{3m}{2L}\\
 &\le A_R+3t^{-2}+\big(2A_R+\tfrac52\big)\frac{m}{L}\\
 &\le A_R+\left(3+\frac{32+5/2}{128}\right)t^{-2}
 \le A_R+4t^{-2}.
 \end{aligned}
\]
Here we used $A_R\le16$ from Section~\ref{sec:lists} and
$M/L=1/(128t^2)$. Taking the supremum over these states and applying
Proposition~\ref{prop:cutoff} gives
\[
 \CLO\le F(M)+12(2/M)^{1/3}\le A_R+16t^{-2}=A_R+64R^{-2/15}.
\]
By the replication argument in Section~2, the differences in
\eqref{eq:series} are nonnegative. With $R=2^{15J}$ the bound just
proved reads $0\le\CLO-A_{2^{15J}}\le64\cdot4^{-J}$. This proves
\eqref{eq:series} and absolute convergence.
\end{proof}

\smallskip\noindent\emph{Stopping rule.}
For any positive rational tolerance $\varepsilon$, take the least integer
$J\ge0$ with $64\le4^J\varepsilon$. Enumerate the admissible lists at
$R=2^{15J}$ and compare their values by cross multiplication, treating
the all-empty list separately. The interval $[A_R,A_R+64/4^J]$ has
rational endpoints and width at most $\varepsilon$.

For the canonical states in \eqref{eq:witness}, we have
\[
 0\le\CLO-\frac{G(P^{(R)})}{I(\rho_R)}
    \le64R^{-2/15}+R^{-1}\longrightarrow0 .
\]
Thus no smaller coefficient holds for all particle numbers.

\section*{Authors' AI disclosure}
GPT-6.3 Astra provided the proof presented in this paper.
The authors revised and formalized the proof.


\begin{thebibliography}{9}
\raggedright
\bibitem{GS} G. M. Graf and D. Schenker.
On the molecular limit of Coulomb gases.
\emph{Commun. Math. Phys.} \textbf{174} (1995), 215--227.
\doi{10.1007/BF02099471}.
\bibitem{UEG} M. Lewin, E. H. Lieb and R. Seiringer.
Statistical mechanics of the uniform electron gas.
\emph{J. \'Ec. polytech. Math.} \textbf{5} (2018), 79--116.
\doi{10.5802/jep.64}.
\bibitem{LLSbound} M. Lewin, E. H. Lieb and R. Seiringer.
Improved Lieb--Oxford bound on the indirect and exchange energies.
\emph{Lett. Math. Phys.} \textbf{112} (2022), 92.
\doi{10.1007/s11005-022-01584-5}.
\bibitem{LO} E. H. Lieb and S. Oxford.
Improved lower bound on the indirect Coulomb energy.
\emph{Int. J. Quantum Chem.} \textbf{19} (1981), 427--439.
\doi{10.1002/qua.560190306}.
\bibitem{Pal} G. K. P\'alsson.
The Lieb--Oxford constant lies below the ion-sphere value.
Preprint (2026). \ax{2612.12980v1}.
\bibitem{Patel} R. Patel.
Capped thinning and weighted lenses for the Lieb--Oxford inequality.
Preprint (2026). \doi{10.5281/zenodo.25140197}.
\bibitem{Ros} M. Rosenzweig.
Fixed-particle-number optimizers for the Lieb--Oxford inequality.
Preprint (2026). \ax{2608.17155v1}.
\bibitem{Yang} Y. Yang.
Certified finite-cell approximations for the two-particle Lieb--Oxford problem.
Preprint (2026). \doi{10.5281/zenodo.23990201}.
\end{thebibliography}
\end{document}